\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{array,xcolor}
\definecolor{ink}{HTML}{164A69}
\usepackage[colorlinks,allcolors=ink,pdfauthor={YURI ODAGIRI},pdfsubject={Preprint},pdftitle={Algebraically independent Cantor sets with prescribed irrationality exponents of linear combinations}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\overline{\Q}}
\newcommand{\one}{\mathbf 1}
\newcommand{\bits}{\{0,1\}^{\N}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\eps}{\varepsilon}
\title{\bfseries Algebraically independent Cantor sets\\with prescribed irrationality exponents\\of linear combinations}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 24 December 2026\\[2pt]\small \href{https://doi.org/10.5281/zenodo.25584554}{doi:10.5281/zenodo.25584554}\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
For every real $\tau\ge2$ we construct an algebraically independent
Cantor set in which points have irrationality exponent two, sums of
distinct pairs have exponent $\tau$, and differences are Liouville.
We determine the exponent of every nontrivial rational linear combination
from its coefficients. Almost every fair bit sequence works simultaneously
for all $\tau$ and all orderings of the nonempty finite binary words.
A recursion selects one such sequence by finite rational comparisons.
For integers $A,d\ge2$, signed series with denominators $A^{d^j}$
give the same coefficient rule with finite exponents $d$ and $d^2$.

For nonintegral rational $A>1$, let $E$ be the set of exponents,
including $+\infty$, of series with denominators $\fl{A^{3^j}}$,
infinite support and a finite rational coefficient alphabet.
Using only coefficients in $\{1,2,3\}$, we construct an algebraically
independent Cantor set $K$ on which the triple of exponents of
$2x-y$, $3x-y$ and $3x-2y$ equals $F(y)$ whenever $x\ne y$.
The continuous map $F$ on $K$ has range $E^3\setminus\{(2,2,2)\}$
and every fiber is Cantor. We prove the corresponding law for all
reduced ratios $u/v>1$ from each alphabet $\{1,\ldots,m\}$, $m\ge2$.
The vector of twos must be omitted if every fiber is to be Cantor.
The results are formalized in Lean~4.
\par\smallskip
{\footnotesize\noindent\textit{2020 Mathematics Subject Classification.} 11J82, 11J85, 28A80.
\par}
\end{abstract}

\section{The simultaneous law}
For $z\in\R$ write $\mu(z)$ for the supremum of the real $\gamma$ for which
\[
       0<|z-p/q|<q^{-\gamma}
\]
holds for infinitely many reduced fractions, with $q>0$. The value $+\infty$
is allowed. We call a set Cantor if it is homeomorphic to the space $\bits$
of infinite binary sequences with the product topology.

\begin{theorem}\label{main}
For each real $2\le\tau<\infty$ there is a Cantor set $K_\tau\subset\R$
algebraically independent over $\A$ with the following property.
For every integer $r\ge1$, all pairwise distinct $x_1,\ldots,x_r\in K_\tau$
and every $c\in\Q^r\setminus\{0\}$, put $S=\sum_i c_i$. Then
\begin{equation}\label{law}
 \mu\left(\sum_{i=1}^r c_i x_i\right)=
 \begin{cases}
 +\infty & S=0,\\
 \tau & S\ne0\ \text{and }2c_i=S\text{ for some }i,\\
 2 & \text{otherwise}.
 \end{cases}
\end{equation}
\end{theorem}

Thus $\mu(x)=2$, $\mu(x+y)=\tau$ and $\mu(x-y)=+\infty$ for distinct
$x,y\in K_\tau$. Sums of three or more distinct points have exponent two.
The coefficient vector $(2,1,1)$ gives exponent $\tau$. Individual zero
coefficients cause no change. At $\tau=2$ the finite alternatives coincide.

We can also vary the exponents \emph{within} a single set.
In Section~\ref{jointsec} we keep $\mu(x)=\mu(x+y)=2$ and
$\mu(x-y)=+\infty$. For any fixed $x$ in the set, we can prescribe
$\mu(2x-y)$ and $\mu(3x-y)$ independently over the entire spectrum
of the chosen floor denominators. Each prescription holds on a Cantor
subset of points $y\ne x$. The construction also determines the
exponent of every nontrivial rational linear combination.

The difference law alone forces a restriction on the size of $K_\tau$.

\begin{proposition}\label{zero}
If $K\subseteq\R$ and $\mu(x-y)=+\infty$ for every two distinct points
$x,y\in K$, then $\dim_H K=0$.
\end{proposition}
\begin{proof}
For nonempty $K$ fix $x_0\in K$. Every element of
$(K-x_0)\setminus\{0\}$ is Liouville. On a bounded interval the
approximation intervals of radius $q^{-M}$ number $O(q)$ at each
denominator. Given $s>0$, take $M>1$ with $Ms>2$. The sum of the
$s$th powers of their diameters converges, and the tails cover all
Liouville numbers there. Countable stability and translation invariance
give the claim.
\end{proof}

\paragraph{Comparison with constant exponents.}
Mycielski's results already give two simultaneous laws. One can make
\emph{every} nontrivial rational linear combination of distinct points
of an algebraically independent Cantor set Liouville. Indeed, the irrational
numbers that are not Liouville form a meagre set, since the Liouville
numbers form a dense $G_\delta$. By \cite[\S4, item~2, p.~144]{M}
there is an algebraically independent perfect set whose generated field
avoids this meagre set.

One can also make every such combination have exponent two. The
irrationals with $\mu(z)>2$ form a null set. Indeed, on each bounded
interval the preceding covering argument with $s=1$ applies to every
rational $M>2$, and countably many such intervals cover $\R$. By \cite[\S3, Corollary and Theorem~2, p.~168]{M67}
there is a perfect set whose generated field avoids this null set,
and it contains an algebraically independent perfect subset.
In both applications we may take a Cantor subset. Algebraic independence
ensures that the combinations are irrational.

Theorem~\ref{main} assigns both behaviours within a single set and,
for $\tau>2$, a third exponent of our choice. The coefficients alone
decide which occurs, in every arity. Moreover, Proposition~\ref{ai}
and Theorems~\ref{six} and~\ref{orbit} prove independence for the entire
images of their respective constructions, almost surely in the first case.
For integers $A,d\ge2$, Theorem~\ref{integer} gives an algebraically
independent Cantor set of signed series with denominators $A^{d^j}$.
The three cases of \eqref{law} give $+\infty$, $d^2$ and $d$,
respectively. Thus $d=2$ gives \eqref{law} with $\tau=4$.
Every coordinate uses every exponent $d^j$.
The integer-base criterion of \cite{F} detects
independence from the recurring sign vectors on this common support.

\paragraph{Points and sums.}
Bugeaud \cite[Theorem~2]{B} constructs uncountably many points of each
prescribed finite exponent at least two in the middle-third Cantor set.
A different question is which numbers admit a representation as a sum
with prescribed exponents of the summands. The category argument of
Erd\H{o}s \cite[p.~60]{E} gives every real number as a sum of two
Liouville numbers. For $W_\lambda=\{z:\mu(z)=\lambda\}$, Schleischitz
\cite[Theorem~3.4, (17) and (20)]{S} proves
$W_{\lambda_0}+W_{\lambda_1}\supseteq W_2$ for finite real exponents
with $\min(\lambda_0,\lambda_1)>(5+\sqrt{17})/2$. The weak inequality
in \cite[(6)]{S} gives the same supremum by decreasing the exponent.
In Theorem~\ref{main} the set of admissible summands is fixed before
any tuple is chosen.

\paragraph{Elementary conventions.}
For irrational $z$, the pigeonhole principle applied to the fractional
parts of $0,z,\ldots,Qz$ gives $1\le q\le Q$ and $|qz-p|<1/Q$.
Reduction gives $\mu(z)\ge2$, since the errors tend to zero.
Multiplying by a nonzero rational $a/b$ preserves the exponent. Indeed,
the transformed error is multiplied by $|a/b|$, the reduced denominator
is at most $|b|q$, and the resulting fractions remain distinct. Decreasing
a positive exponent by any positive amount absorbs fixed constants.
Applying the same argument to $b/a$ gives equality.

\section{One random expansion for all paths}
Outside a sparse family of blocks the paths share every digit, so a
linear combination with $S=0$ has arbitrarily long stretches of
cancellation. Inside a block we reverse the signs on paths with a given
prefix. Eventually this changes at most one coefficient in a fixed tuple,
replacing $S$ by $S-2c_i$. The length of the block determines the
exponent forced by this second kind of cancellation. Cubic spacing leaves
a long interval of fresh common digits between blocks. At any large
cutoff the last block is the only one whose length can be comparable
to the number of digits seen. We will count all possible choices on
that block together.

List all nonempty finite binary words without repetitions as $w_1,w_2,\ldots$,
for instance in order of length and then lexicographically. Write $w\prec\omega$
when $w$ is a prefix of the infinite path $\omega$.

\begin{lemma}\label{prefix}
Fix distinct paths $\omega_1,\ldots,\omega_r$. All sufficiently late words
match at most one of the paths. For each $i$, infinitely many words match
precisely $\omega_i$ among these paths. If each match changes $+1$ to $-1$,
the resulting dot products with $c$ are eventually $S$ or $S-2c_i$.
\end{lemma}
\begin{proof}
Choose a length exceeding the first place of disagreement of each pair.
Only finitely many listed words are shorter. At each greater length the
prefix of $\omega_i$ matches only that path. Flipping the sign of its term
subtracts $2c_i$ from the dot product.
\end{proof}

Fix $\tau$ and an integer $n_1>\tau+2$. For $t\ge1$ set
\[
 n_{t+1}=n_t^3,\qquad L_t=\fl{\tau n_t},\qquad B_t=(n_t,L_t]\cap\N.
\]
The blocks are disjoint and $L_t<n_{t+1}$. Choose one sequence of
independent fair bits $(b_j)_{j\ge1}$. Use the same bits for every path and define
\begin{equation}\label{random}
 x_\omega=\sum_{j\ge1}s_j(\omega)b_j2^{-j},\qquad
 s_j(\omega)=
 \begin{cases}
 -1 & j\in B_t\text{ and }w_t\prec\omega\text{ for some }t,\\
 +1 & \text{otherwise}.
 \end{cases}
\end{equation}
For every sample this map is continuous. Each sign depends on finitely
many coordinates and the tail beyond $N$ has absolute value at most $2^{-N}$.

\begin{theorem}\label{universal}
Almost surely one sequence $(b_j)$ has the following property.
For every real $\tau\ge2$, every integer $n_1>\tau+2$ and every
bijective listing of the nonempty finite binary words, the image in
\eqref{random} is an algebraically independent Cantor set over $\A$
satisfying \eqref{law}.
\end{theorem}

To select one sequence explicitly, fix the enumeration of finite
tests in Section~\ref{algorithm}, with each family scheduled in all
four residue classes modulo four. For a word $w$ of length $n$ let
$Q_n(w,x)$ be the sum of the scores at its child $wx$ of all tests
admitted through stage $n$, counted with multiplicity.

\begin{theorem}\label{effective}
Starting with the empty word, choose the bits by the rule
\[
 b_{n+1}=1\quad\Longleftrightarrow\quad
 Q_n(b_1\cdots b_n,1)<Q_n(b_1\cdots b_n,0)\qquad(n\ge0).
\]
Each step compares rational numbers and chooses zero in case of a tie.
The rule determines a unique sequence, which has the simultaneous
property of Theorem~\ref{universal}.
\end{theorem}

The parameters and the listing may be chosen after seeing the bits.
The resulting set can depend on these choices. We prove
Theorem~\ref{universal} in Sections~\ref{indsec}--\ref{approx}, obtaining
Theorem~\ref{main} as a consequence. Section~\ref{algorithm} turns the
finite counts into an algorithm proving Theorem~\ref{effective}.
Starting with the empty word, $j$ applications of the rule give
the first $j$ bits. The scores use no input from $\tau$, $n_1$ or the
listing of words in \eqref{random}.
We count prefixes admitting any witnessing pattern before passing to
almost sure statements. If the resulting probabilities are summable,
the probability of any failure beyond a given stage is at most the
corresponding tail sum. Thus almost surely there are only finitely many
failures. We may intersect these full measure events over countably
many tests. This order also covers paths selected after seeing the sample.

\section{Algebraic independence}\label{indsec}
Write the expansion as a common translation of a family supported
only on the blocks. Put
\[
 U=\sum_{j\ge1} b_j2^{-j},\qquad
 V_t=\sum_{j\in B_t}b_j2^{-j},\qquad
 y_\omega=-2\sum_{t:w_t\prec\omega}V_t .
\]
Thus $x_\omega=U+y_\omega$. The two terms on the right use the same bits.

\begin{proposition}\label{ai}
Whenever $V_t>0$ for all sufficiently large $t$, the family
$(y_\omega)_{\omega\in\bits}$ is algebraically independent over $\A$.
Almost surely, simultaneously for all choices in Theorem~\ref{universal},
this positivity holds and the translated family
$(x_\omega)_{\omega\in\bits}$ is algebraically independent over $\A$.
\end{proposition}
\begin{proof}
For each $n_1$ the probabilities of $V_t=0$ at $\tau=2$ are $2^{-n_t}$
and are summable. Every larger $\tau$ only enlarges the blocks. This
proves simultaneous eventual positivity, since $n_1$ is integer.
First fix any sample satisfying the eventual positivity condition.
For a tuple of distinct paths write $y=(y_{\omega_i})$ and let $v_t$
be its truncation through $L_t$. Each coordinate of $v_t$ belongs to
$2^{-L_t}\Z$ and differs from its limit by at most $2^{1-n_{t+1}}$.
For every polynomial $P\in\Q[X_1,\ldots,X_r]$ of degree $D$ we have
\begin{equation}\label{small}
 P(y)=0\quad\Longrightarrow\quad P(v_t)=0\quad\text{for all sufficiently large }t .
\end{equation}
Indeed, on a fixed bounded box $P$ is Lipschitz. Thus the value at $v_t$
is $O_P(2^{-n_{t+1}})$, whereas a nonzero value has modulus at least
$2^{-DL_t}$ divided by a fixed common denominator of the coefficients.

Fix a coordinate $i$. Infinitely often $v_{t+1}=v_t-2V_{t+1}e_i$
by Lemma~\ref{prefix}. If $P(y)=0$, write
$P(v+s e_i)=\sum_{j=0}^D P_j(v)s^j$.
If some $P_j(y)$ is nonzero, take the least such $j$.
Equation~\eqref{small} applied to the earlier coefficients makes them
vanish at all sufficiently late $v_t$. Along the indicated subsequence,
divide $P(v_{t+1})=0$ by $(-2V_{t+1})^j$ and let $t$ tend to infinity.
This forces $P_j(y)=0$, a contradiction. Thus every rational polynomial
relation at $y$ holds along each coordinate line through $y$. Applying
this successively to rational translates of the polynomial shows that
it vanishes on $y+\Q^r$, hence identically.

\smallskip
\noindent\emph{The common translation.}
Independence of the corrections alone does not imply independence
after adding the same number to every coordinate. We exploit the
fact that a long interval of digits contributes to $U$ while making
no change to the recorded corrections. A polynomial relation would
force almost all those free digits to be determined by a much shorter
record.

For a nonzero rational polynomial $P$ and $x=U\one+y$, where $\one$ is the vector
of ones, the polynomial $P(x+s\one)$ is nonzero at $s=-U$.
Thus if $P(x)=0$ there is a finite order $d\ge1$ of vanishing at
$s=0$. Factoring out $s^d$ leaves a polynomial bounded away from
zero near the origin. This gives positive integers $K,l$
such that
\[
 |s|^d\le K|P(x+s\one)|\qquad (|s|\le 2^{1-l}).
\]
Fix $r,P,d,K,l,n_1$ and a rational $T\ge2$ with $T+2<n_1$.
Consider all samples with some $\tau\in[2,T]$, listing and tuple
satisfying this inequality and $P(x)=0$. For large $t$ put
$L=\fl{Tn_t}$ and $k=(r+2)L$. For every such choice the corrections
have zero digits from $L+1$ through $n_{t+1}$.
We bound the outer probability by a union of binary cylinders, so
no measurable choice of witnesses is needed. For each sample choose
one witness. Record the first $l$ bits,
the $r$ binary strings of length $L$ giving the digits of $-y_i/2$
through that position, and bits $k+1,k+2$ of the sample.

The last two bits will resolve a possible carry at the cutoff.
If two records agree, then $s=U'-U$ satisfies $|s|\le 2^{1-l}$.
The two corrections differ coordinatewise by at most $4\cdot2^{-n_{t+1}}$.
Since $P(x')=0$, the Lipschitz estimate gives
$|s|^d\ll_{P,K}2^{-n_{t+1}}$, hence $|s|<2^{-(k+2)}$ for all large $t$.
The two unsigned truncations through $k+2$ differ by less than three
grid steps. Their last two bits agree, so the difference is a multiple
of four steps. The truncations therefore coincide. There are at most
$2^{l+rL+2}$ such prefixes of length $k+2$, giving outer probability
at most $2^{l-2L}$, which tends to zero. The countable union over
$r,P,d,K,l,n_1,T$ excludes every relation simultaneously, since
every admissible $\tau$ lies below such a rational $T$.

Finally a polynomial over $\A$ involves only finitely many algebraic
coefficients. Taking the product of its conjugates over the normal
closure of their field gives a nonzero rational polynomial vanishing
at the same tuple. This proves both assertions over $\A$.
\end{proof}

On this event of probability one the map \eqref{random} is injective.
Its compact domain and Hausdorff target make it a homeomorphism onto its image. Every nontrivial
rational linear combination of distinct coordinates is irrational.

\section{Rational approximants to binary prefixes}\label{approx}
Fix $r$ and a nonzero integer vector $c$, which suffices by rational scaling.
Write
\[
 C=\sum_i |c_i|\ge1,\qquad a_j=\sum_i c_i s_j(\omega_i),\qquad
 z=\sum_i c_i x_{\omega_i},\qquad z_N=\sum_{j=1}^N a_j b_j2^{-j}.
\]
Then $|a_j|\le C$ and $|z-z_N|\le C2^{-N}$ for every continuation.

We use one arithmetic count. It will matter when a long zero block
forces a rational approximant close to a dyadic truncation $b/D$.
The determinant $qb-Dp$ then occupies a short interval around zero.
The exact equality must be counted separately.

\begin{lemma}\label{det}
Let $D,q$ be positive integers and $H\ge0$ real. In one period $0\le b<D$
there are at most $2\fl H$ pairs of integers $(b,p)$ with
\[
                0<|qb-Dp|\le H .
\]
\end{lemma}
\begin{proof}
Put $g=\gcd(D,q)$. There are at most $2\fl{H/g}$ possible nonzero
determinants, all divisible by $g$. Each determines $b$ modulo $D/g$
and thus allows at most $g$ choices in one period. Each $b$ fixes $p$.
\end{proof}

\subsection{Proof of Theorems~\ref{main} and~\ref{universal}}
Work first on the event of Proposition~\ref{ai}. If $S=0$, all coefficients
outside the blocks vanish. The rational $z_{L_t}$ has reduced denominator
at most $2^{L_t}$ and error at most $C2^{-n_{t+1}}$. Since $z$ is irrational
and $n_{t+1}/L_t\to\infty$, this gives $\mu(z)=+\infty$.

Suppose henceforth that $S\ne0$. A \emph{zero block} is one on which $a_j=0$,
regardless of the bits. By Lemma~\ref{prefix} there are infinitely many
zero blocks exactly when $2c_i=S$ for some $i$. For each such block $(n,L]$
the rational $z_n$ has denominator at most $2^n$ and error at most $C2^{-L}$.
If they recur, $\mu(z)\ge\tau$ since $L=\fl{\tau n}$.
In both lower bounds the errors are positive and tend to zero, so there are
infinitely many distinct reduced fractions. In all cases $\mu(z)\ge2$.

\paragraph{The upper bounds.}
Fix a positive rational $\eps$. To prove an upper bound $\alpha$ equal
to $2$ or $\tau$, take $m\ge1$ and set $N=\lceil(\alpha+\eps)m\rceil$.
We must exclude, eventually, reduced fractions with
\begin{equation}\label{bad}
  2^m\le q<2^{m+1},\qquad |z-p/q|\le 2^{-(\alpha+\eps)m}.
\end{equation}
Since $2^{-(\alpha+\eps)m}<2^{1-N}$, such a fraction lies within
$(C+2)2^{-N}$ of $z_N$. We count the prefixes passing this finite test. Choose an integer $k$ with
$\eps k>6+3\tau$, and put $d=\fl{m/k}$. We claim that the proportion
of excluded prefixes in each of the following tests is $O_C(2^{-d})$.
For the test at $\alpha=\tau$ allow all path tuples. For $\alpha=2$
fix a block index $J$ and require that no block of index at least $J$
meeting the observed digits has coefficient zero. This second test
will apply whenever only finitely many zero blocks occur.

Let $(n,L]$ be the last block starting before $N$, and set
$F=\min(L,N)$. Let $A$ be the end of the preceding block. These indices
depend only on $N$ and the schedule. For large $m$ the block index
exceeds any fixed $J$, and $A=\fl{\tau n^{1/3}}\le d$.
Indeed $n\le N=O_{\tau,\eps}(m)$, whereas $d$ grows linearly in $m$.
After digit $A$ there are just three runs, with respective endpoints
$n,F,N$ and coefficients $S,a,S$. The last run may be empty.
The choice of $k$ gives $N\ge 2m+2+4d$ for large $m$.

For each excluded binary string choose a witnessing tuple and fraction.
Given that fraction, the partial sums $z_j$ at the four cuts $A,n,F,N$
can each be specified using $O_C(1)$ choices. Indeed
$|z_j-p/q|\le 3(C+2)2^{-j}$ and $2^jz_j$ is an integer.
On a run with a known nonzero coefficient the two endpoint sums
determine its bits uniquely by the ordinary finite binary expansion.
We can therefore count records that determine a prefix without
identifying the paths producing it. When $a\ne0$ all three runs
can be recovered. When $a=0$ we must pay for the middle bits.
A short middle run leaves enough bits after it to do this directly.
For a long one the extra saving comes from the determinant count.

\paragraph{Nonzero middle coefficient.}
There are $O_C(2^{2m})$ fractions in the bounded range under consideration
and at most $2C+1$ choices of $a$. Record the first $A$ bits, the
fraction, $a$ and the endpoint data. This determines the whole string,
so the proportion is $O_C(2^{A+2m-N})$. This case covers the test
at $\alpha=2$ with the cutoff.

\paragraph{Zero middle coefficient and $F+A+d\le N$.}
Record the first $F$ bits and $z_A$, which has $O_C(2^A)$ possible
values. These data determine $z_F=z_n$. Candidate fractions are
within $O_C(2^{-F})$ of $z_F$ and are at least $2^{-2m-2}$ apart.
There are $O_C(1+2^{2m-F})$ choices. Once the fraction and $z_N$
are specified, the remaining bits are determined. The proportion is
$O_C(2^{A+F-N}+2^{A+2m-N})$.

\paragraph{Zero middle coefficient and $F+A+d>N$.}
Here $\alpha=\tau$ and
$F>N-2d\ge \tau m+(4+3\tau)d$. Thus $F\ge 2m+2+A+d$ and
$n\ge m+1+A+d$, using $F\le\tau n$.
Put $D=2^n$ and $z_n=b/D$. Since $z_n=z_F$ we have
\begin{equation}\label{detbound}
             |bq-Dp|\le 3(C+2)2^{n+m+1-F}.
\end{equation}
If the determinant is nonzero, Lemma~\ref{det} applies in $O_C(1)$
periods, translating $b$ by multiples of $D$ and adjusting $p$.
Summing over $q$ leaves $O_C(2^{n+2m-F})$ possible triples $(b,p,q)$.
There is no additive constant in this bound. In particular,
if the right side of \eqref{detbound} falls below one, this case
contributes nothing.
If the determinant vanishes, the reduced denominator divides $2^n$,
so $q=2^m$. There are $O_C(2^m)$ such triples. In either case record
also the first $A$ bits, the choice of $z_A$ given the fraction, and
all $N-n$ bits after digit $n$. The intervening run is determined.
The proportion is therefore $O_C(2^{A+2m-F}+2^{A+m-n})$.

\paragraph{Uniformity in the parameters.}
Each bound is $O_C(2^{-d})$. In fact this count applies to all witnesses
at fixed integer data $C,S,d,A,n,F,N,m$, with $S\ne0$, $A\le n\le F\le N$
and $2m+2+A+d\le N$. Allow arbitrary bounded integer digits through
$A$ and all middle coefficients $|a|\le C$. In the last case with
$a=0$ and $F+A+d>N$, impose the two inequalities
$n\ge m+1+A+d$ and $F\ge2m+2+A+d$ derived above. The records still
determine the observed bits since they retain the initial bits and
specify the required partial sums. Thus no choice of a real parameter
or listing enters these counts.

Fix a positive integer $R$. For each $d\ge1$ take the union over
$A,n,F,N,m<Rd$. The probability is $O_C((Rd)^5 2^{-d})$, summable
in $d$. Almost surely for every integer $C,S,R$ with $S\ne0$ there
are no such witnesses for all sufficiently large $d$. Intersect this
event with that of Proposition~\ref{ai}. Now choose the parameters,
the listing, the tuple and the coefficients. For each $\eps$ and the
corresponding $k$, one can fix $R$ so large that $N<Rd$ eventually,
since $N=\lceil(\alpha+\eps)m\rceil$ and $d=\fl{m/k}$.
All five integer indices are then covered. A larger exponent would give
\eqref{bad} infinitely often for some rational $\eps>0$, a contradiction.
This proves Theorem~\ref{universal} and hence Theorem~\ref{main}.\qed

\section{Computing a universal sequence}\label{algorithm}
Constructive Borel--Cantelli arguments produce computable points
that eventually avoid events of effectively summable probabilities
\cite{GHR}. Here we choose the bits directly by conditional
probabilities. The main task is to turn every obstruction into a
test on a finite prefix, uniformly over the real parameters.

The estimates for rational approximation already count forbidden
finite strings. The proof of independence in Section~\ref{indsec}
requires an extra step. A test for an exact polynomial relation
involves an unknown real number. We replace it by a finite test for
an \emph{isolated} approximate root.

\subsection{Choosing the next bit}
A test is a finite set of forbidden words of one length. Its mass is
the fraction of words of that length it forbids. The score at a prefix
is the conditional mass given that prefix, computed by counting
extensions. Once the prefix reaches the test length the score is zero
or one. At every prefix the two child scores average to the parent score.

We fix the effective numbering specified in Section~\ref{formal}.
Each code $i\ge0$ specifies a residue $\delta\in\{0,1,2,3\}$ and a
family of tests indexed by $d\ge0$. The three kinds of families below
test for an interval of zeros, a rational approximation or an isolated
approximate polynomial root. Every choice of family data occurs with
each of the four residues. A code that fails to decode selects the
first family with residue zero.

At stage $n$, after $n$ bits, consider codes $0,\ldots,n$, each at
$d=4n+\delta$ for its own residue. Admit each test if and only if its
mass is at most $2^{-3n-1}$. Keep all tests admitted so far, counting
repeats. Choose the child with smaller total score, breaking ties in
favour of zero.

Conditioning on $n$ bits increases mass by at most $2^n$. Consequently
the new tests add at most
\[
 (n+1)2^n2^{-3n-1}\le 2^{-n-1}
\]
to the total score. The choice of child does not increase this total,
so after $n+1$ bits it is at most $1-2^{-n-1}$. An admitted test can
therefore never be violated. For any fixed family of mass
$O(d^5 2^{-d})$, choose one code for each residue. Eventually all four
codes are at most $n$ and the masses at $d=4n+\delta$ are below the
threshold, since $n^5 2^{-4n}=o(2^{-3n})$. This gives avoidance for
every sufficiently large $d$ without computing the implied constant.

\subsection{The tests}
The numbering includes zero values of all natural number parameters.
The mass estimates below are needed only under the indicated hypotheses.

\paragraph{Intervals of zeros.}
The first test forbids words of length $2d$ with
$b_{d+1},\ldots,b_{2d}$ all zero. Its mass is $2^{-d}$, including
mass one at $d=0$. Avoidance for large $d$ ensures $V_t>0$
eventually for every schedule by taking $d=n_t$.

\paragraph{Rational approximations.}
Use one family for each pair of integers $C,R\ge0$ and $S\in\Z$.
Forbid a word of length $Rd$ if it has a witness of the following
form. Take integers
$0\le A,n,F,N,m<Rd$ with $A\le n\le F\le N$ and $2m+2+A+d\le N$.
Take integer digits $h_j$ for $1\le j\le N$ and an integer $a$,
all of absolute value at most $C$. The first $A$ digits are free.
On $(A,n]$, $(n,F]$ and $(F,N]$ take $h_j$ equal to $S b_j$, $a b_j$
and $S b_j$, respectively. If $a=0$ and $F+A+d>N$, also require
$n\ge m+1+A+d$ and $F\ge2m+2+A+d$. Finally require a reduced fraction
$p/q$ with $1\le q<2^{m+1}$ and $|p|\le3C2^{m+1}$ such that
\[
 \left|\sum_{j=1}^N h_j2^{-j}-p/q\right|\le C2^{-N}.
\]
The numerator bound follows from this inequality and $|h_j|\le C$.
For $S\ne0$ the count in Section~\ref{approx} gives mass
$O_{C,R}(d^5 2^{-d})$. Dropping the lower cutoff $2^m$ on $q$
preserves that estimate. In the zero determinant case, summing over
all powers of two up to $2^m$ still costs $O_C(2^m)$. For the
application choose $C\ge\sum_i|c_i|+2$ to cover the truncation error.

\paragraph{Isolated approximate roots.}
Fix a rational polynomial $P$ in $r$ variables and nonnegative integers
$D,M,l$. Put $J=d$, $k=(r+1)J$ and $L=Dk+J$.
For a word $w$ of length $L$ write $U_w=\sum_{j=1}^L w_j2^{-j}$.
Form all $r$ corrections $z_i=-2\sum_{j=1}^J a_{ij}2^{-j}$
with arbitrary bits $a_{ij}$. Forbid $w$ if, for some such vector $z$,
\[
 |P(U_w\one+z)|\le M2^{-L}
\]
and $w$ is the unique word passing this inequality for the same $z$
among words with the same first $l$ bits and the same bits after
position $k$. For $l>L$ pad the word on the right with zeros for the
prefix comparison. For $k\ge L$ the suffix is empty. Each choice of
corrections and outer bits gives at most one forbidden word. For
$D\ge1$ we have $k\le L$, so the mass is bounded by
$2^{rJ+l+L-k-L}=2^{l-J}$.

\begin{proof}[Proof of Theorem~\ref{effective}]
The score comparison extends each finite word by exactly one bit.
Induction gives compatible prefixes of every length and proves uniqueness.
For the resulting sequence suppose that a
nonzero rational polynomial $P$ vanishes at $x=U\one+y$ for some
admissible parameters and distinct paths. By the first family and
Proposition~\ref{ai}, $P(y)\ne0$. As in Section~\ref{indsec}, choose
$D,K,l\ge1$ with
\[
 |s|^D\le K |P(x+s\one)|\qquad (|s|\le2^{1-l}).
\]
Choose $M$ larger than three times a Lipschitz constant for $P$ on
$[-6,6]^r$ in the maximum norm. Take $J=L_t$ for large $t$.
Then $L=D(r+1)J+J\le n_{t+1}$. With $w$ the actual prefix of
length $L$ and $z$ the corrections through $J$, the absence of further
correction digits through $L$ gives
$\|x-U_w\one-z\|_\infty\le3\cdot2^{-L}$.
So $w$ passes the inequality in the last test.

If $v$ also passes for the same corrections and outer bits, put
$s=U_v-U_w$. Agreement on the first $l$ bits gives $|s|\le2^{1-l}$.
The Lipschitz estimate now gives
\[
 |s|^D\le K |P(x+s\one)|\le2KM2^{-L}<2^{-kD}
\]
for large $t$. But agreement on the last $L-k$ bits gives
$s\in2^{-k}\Z$, so $s=0$ and $v=w$. Thus an eventually avoided test
forbids the actual prefix, a contradiction.

This proves independence, also over $\A$ by the same conjugation
argument as before. The lower bounds of Section~\ref{approx} therefore
apply. Avoidance of the second family gives the upper bounds for every
choice of parameters, as required.
\end{proof}

\section{Explicit Cantor sets from reciprocal floors}\label{floorsec}
We now apply the prefix rule to a deterministic series. We first prove
bounds valid even at integer bases. For nonintegral rational bases,
we obtain Theorem~\ref{main} first at $\tau=6$ and then for a family
of exponents determined by the ternary Cantor set.

Fix a rational $A>1$ and write $P_j=\fl{A^{3^j}}$ for $j\ge1$.
The reason for the base three can be seen by comparing a partial
sum with its next term. The product of the denominators through index $j$
is at most $A^{3+\cdots+3^j}$. The next reciprocal has size comparable
to $A^{-3^{j+1}}$. The ratio of these exponents tends to two.
Skipping the next term multiplies the numerator of the ratio by three.
The prefix rule will arrange for such omissions to recur in exactly
the required cases.

For the listing of Section~2 define
\[
 \epsilon_j(\omega)=
 \begin{cases}
 -1 & j=2^t,\ t\ge1,\ w_t\prec\omega,\\
 +1 & \text{otherwise},
 \end{cases}
 \qquad X_\omega=\sum_{j\ge1}\frac{\epsilon_j(\omega)}{P_j}.
\]
For a tuple $\omega=(\omega_1,\ldots,\omega_r)$ of distinct paths and $c\in\Q^r\setminus\{0\}$, retain exactly those
$j$ for which $a(j)=\sum_i c_i\epsilon_j(\omega_i)\ne0$.

\begin{proposition}\label{growth}
There are infinitely many retained indices. For their increasing
enumeration $j_1<j_2<\cdots$, put
\begin{equation}\label{growthrate}
 G(c,\omega)=\limsup_{\ell\to\infty}
   \frac{3^{j_{\ell+1}}}{\sum_{k=1}^{\ell}3^{j_k}}.
\end{equation}
Then $G(c,\omega)$ equals the right side of \eqref{law} with $\tau=6$,
including the value $+\infty$ when $S=0$.
\end{proposition}
\begin{proof}
Off the powers of two the coefficient is $S$. By Lemma~\ref{prefix}
each single flip occurs infinitely often and no other nontrivial flip
persists. A vector orthogonal to the all-positive row and every single
flip has $S=0$ and $S-2c_i=0$ for every $i$, so it is zero.
This proves the infinitude assertion.

Let $D(j)$ be the sum of the retained weights through a retained $j$.
Always $3^j\le D(j)<3^{j+1}/2$. If $S=0$, retained indices are powers
of two, so successive gaps tend to infinity and the ratios diverge.
For $S\ne0$, omissions can occur only at powers of two. They are finite
in number unless some $2c_i=S$, in which case they recur infinitely often.
With finitely many omissions, $D(j)/3^j\to3/2$ and the next index is
eventually $j+1$, giving the limit two.

With infinitely many omissions, all sufficiently late omissions are
isolated. Just before an omission the next retained index is $j+2$.
For any fixed $k$, the last $k$ indices through such a $j$ are eventually
all present. Hence
\[
 \tfrac32(1-3^{-k})\le D(j)/3^j<\tfrac32.
\]
First let $j$ grow along these indices, then let $k$ grow. The ratio
there tends to $9/(3/2)=6$. All remaining late ratios are at most three.
\end{proof}

\begin{theorem}\label{explicit}
For every rational $A>1$ the map $\omega\mapsto X_\omega$ is a
homeomorphism onto a Cantor set. For distinct paths and a nonzero rational
vector $c$, the number $z=\sum_i c_iX_{\omega_i}$ is irrational and
\[
                      \mu(z)\ge G(c,\omega).
\]
In particular every nontrivial zero-sum combination is Liouville,
and the sum of any two distinct points has exponent at least six.
\end{theorem}

\begin{proof}
Since $1/P_j\le2A^{-3^j}$, the series converges uniformly and the
map is continuous. By rational scaling we may take $c$ integral.
The coefficients $a(j)$ are then integers bounded by $C=\sum_i|c_i|$.
Write $s_\ell$ for the partial sum through $j_\ell$. A common denominator is
\[
     Q_\ell=\prod_{k=1}^{\ell}P_{j_k}
       \le A^{D(j_\ell)},\qquad
     D(j_\ell)=\sum_{k=1}^{\ell}3^{j_k}.
\]
This upper bound needs no coprimality assumption. Set $h=j_{\ell+1}$ and
$H=A^{3^h}$. The first term after $s_\ell$ has absolute value between
$H^{-1}$ and $2C H^{-1}$. All subsequent terms together have absolute
sum at most $2C H^{-3}/(1-A^{-1})$, by comparison with a geometric
series starting at exponent $3^{h+1}$. Consequently, for large $\ell$,
\[
               0<|z-s_\ell|\le (2C+1)A^{-3^h}.
\]
For any $0<s<G(c,\omega)$ there are infinitely many $\ell$ with
$3^h>sD(j_\ell)$. Along these indices the error is at most
$(2C+1)Q_\ell^{-s}$. Reduction only decreases the denominator.
The nonzero errors tend to zero, hence the reduced fractions take
infinitely many distinct values. Decreasing $s$ slightly absorbs the
constant and gives the asserted bound, also when $G(c,\omega)=+\infty$.
It implies irrationality since a rational $u/v$ has distance at least
$1/(vq)$ from every distinct $p/q$, and $G(c,\omega)\ge2$.

Applying this to the difference of two distinct paths proves injectivity.
Compactness now gives the homeomorphism.
\end{proof}

Fixing one path removes the common contribution of the unmarked stages.
The resulting differences satisfy a stronger conclusion than individual
transcendence.

\begin{theorem}\label{differences}
For every rational $A>1$ and every fixed path $\eta$, the family
$(X_\omega-X_\eta)_{\omega\ne\eta}$ is algebraically independent over $\A$.
\end{theorem}

\begin{proof}
Choose distinct paths $\omega_1,\ldots,\omega_r$ other than $\eta$.
Write $z=(X_{\omega_i}-X_\eta)_{i=1}^r$ and let $z_t$ be its partial
sum through stage $2^t$. Only powers of two contribute. Put
$H_t=A^{3^{2^t}}$. Then
\[
 Q_t=\prod_{s=1}^t P_{2^s}\le H_t^{3/2},
 \qquad \|z-z_t\|_\infty\ll_A H_{t+1}^{-1},
 \qquad H_{t+1}=H_t^{3^{2^t}}.
\]
For every rational polynomial $F$ with $F(z)=0$, we have $F(z_t)=0$
for all sufficiently large $t$. Indeed, after clearing the coefficients,
$Q_t^{\deg F}F(z_t)$ is an integer. It tends to zero by the displayed
bounds, since $F$ is Lipschitz on a box containing all the $z_t$ and $z$.

Suppose a nonzero rational relation $F$ of least total degree exists.
For each $i$, Lemma~\ref{prefix} applied to the $r+1$ paths gives
infinitely many $t$ with $z_t=z_{t-1}-2e_i/P_{2^t}$. Both endpoints
are eventually zeros of $F$. Dividing their difference of values by
$-2/P_{2^t}$ and taking the limit gives $\partial_i F(z)=0$.
Minimality now forces every partial derivative to vanish identically,
which is impossible for a nonconstant polynomial in characteristic zero.
The passage to $\A$ is the same as in Proposition~\ref{ai}.
\end{proof}

\paragraph{Nonintegral rational bases.}
We return to $P_j=\fl{A^{3^j}}$. Here the product bound of
Theorem~\ref{explicit} is sharp for every combination.

\begin{theorem}\label{six}
Let $A>1$ be rational and nonintegral. For any bijective listing of the
nonempty finite binary words, the image $\{X_\omega:\omega\in\bits\}$ is an algebraically
independent Cantor set over $\A$ satisfying \eqref{law} with $\tau=6$.
\end{theorem}
\begin{proof}
The Cantor property follows from Theorem~\ref{explicit}.
For any fixed tuple of distinct paths put
$v_j=(\epsilon_j(\omega_i))_{i=1}^r$. These rows belong to the finite
alphabet $\{-1,1\}^r$. Proposition~\ref{growth} says that for every
nonzero $c\in\Q^r$, the scalar sequence $c\cdot v_j$ is nonzero
infinitely often. With $a_i=v_{i+1}$ for $i\ge0$ this is precisely
condition~(1.1) of the companion preprint \cite{F}. Its Theorem~1.2
gives algebraic independence of the coordinates of
$\sum_{j\ge1}v_j/P_j$, hence of every such tuple.
For the scalar series, take $c_j$ in the notation of
\cite[Theorem~1.1]{F} to be $c\cdot v_j$. These coefficients take
finitely many rational values and have infinite support. Thus
$\mu(\sum_i c_i X_{\omega_i})=G(c,\omega)$, and
Proposition~\ref{growth} gives the claimed values.
\end{proof}

\paragraph{Other attainable exponents.}
A single reversal at a power of two produces the value six. To prescribe
a different value, we use a whole word of signs for each prefix test.
Let $\mathcal M_A$ denote the finite irrationality exponents of sums
$\sum_{j\ge1}a_j/P_j$ with infinite support and coefficients in a finite
subset of $\Q$. By \cite[Theorem~1.3]{F}, $\tau\in\mathcal M_A$ if and
only if $t=2/\tau$ belongs to the middle-thirds Cantor set and is no
larger than any shift of its ternary expansion in digits $0,2$.

\begin{theorem}\label{orbit}
For any nonintegral rational $A>1$ and any $\tau\in\mathcal M_A$ with
$\tau\ge6$, the following signed reciprocal series gives an algebraically
independent Cantor set satisfying \eqref{law}. In particular this works
for $\tau=8$ and for $\tau=2\cdot3^m$ with every integer $m\ge1$.
\end{theorem}
\begin{proof}
Write $t=\sum_{i\ge1}2d_i3^{-i}$, $d_i\in\{0,1\}$. Since $t\le1/3$,
we have $d_1=0$. Number the positions by $n=j-1$. In the block $k^2\le n<(k+1)^2$,
$k\ge0$, place the binary word
\[
 \underbrace{1\cdots1}_{k+1}\ d_kd_{k-1}\cdots d_1 .
\]
For the path $\omega$ assign a minus sign exactly at the zeros of
this word when $w_{k+1}\prec\omega$. All other signs are positive.
Let $Y_\omega$ be the sum of the resulting signed reciprocals $1/P_{n+1}$.

Fix a tuple of distinct paths and coefficients as in Theorem~\ref{main}.
If $S=0$, the first $k+1$ positions of each word cancel. Choose $i$
with $c_i\ne0$. Infinitely many words match only path $i$ by
Lemma~\ref{prefix}. Their last position has coefficient $-2c_i\ne0$.
The support thus has unbounded gaps, giving infinite exponent by
\cite[Theorem~1.1]{F}.

For $S\ne0$ every initial run of ones survives. In a sufficiently late
word the coefficient at each zero is either $S$ or $S-2c_i$, with the
same choice throughout the word. If no $2c_i=S$, all late positions
survive and the exponent is two. Otherwise infinitely many words
match only a path with $2c_i=S$. The support keeps the entire prescribed
pattern in those words and can only fill in omissions elsewhere.
The construction in the proof of \cite[Theorem~1.3, \S8]{F} therefore
gives exponent $2/t=\tau$.

These cases also show that every nonzero rational linear form detects
infinitely many sign rows. As in Theorem~\ref{six}, this gives algebraic
independence and hence injectivity. Uniform convergence gives continuity,
so the image is Cantor. Finally, $1/4$ alternates with $3/4$ under
the shift, and $3^{-m}$ shifts to $1$ in $m$ steps through increasing
values. These give the stated examples.
\end{proof}

\section{A single set realizing many exponents}\label{jointsec}
In Theorem~\ref{orbit} we choose $\tau$ before constructing the set.
We now keep one set and vary the point at which we read the exponents.
Fix a nonintegral rational $A>1$ and put
\[
 E=\mathcal M_A\cup\{+\infty\},\qquad
 R_m=\{(u,v)\in\N^2:1\le v<u\le m,\ \gcd(u,v)=1\}.
\]
Give $E$ the topology of the extended real line. For a finite nonempty
index set $R$ write $E_R=E^R\setminus\{(2)_{\rho\in R}\}$.

\begin{theorem}\label{joint}
For every integer $m\ge2$ there is a Cantor set $K$ algebraically
independent over $\A$, each of whose points has an expansion
$\sum_{j\ge1}a_j/P_j$ with $a_j\in\{1,\ldots,m\}$.
There is a homeomorphism $K\to E_{R_m}\times\bits$ whose first
coordinate $F$ satisfies, for all distinct $x,y\in K$,
\[
 \mu(x)=\mu(x+y)=2,\qquad \mu(x-y)=+\infty,\qquad
 \mu(ux-vy)=F(y)_{(u,v)}\quad ((u,v)\in R_m).
\]
In particular $F$ is a continuous surjection with Cantor fibers.
For every nontrivial rational linear combination $\sum_i c_i x_i$
of distinct points of $K$, put $S=\sum_i c_i$. Its exponent is
infinite if $S=0$ and is given by \eqref{jointlaw} below if $S\ne0$.
\end{theorem}

For $m=3$ the ordered triple
\[
 \big(\mu(2x-y),\ \mu(3x-y),\ \mu(3x-2y)\big)
\]
equals $F(y)$ for $x\ne y$ and ranges over $E^3\setminus\{(2,2,2)\}$.
The Cantor fibers are those of $F$ on all of $K$. For a fixed $x\in K$,
each fiber contains a Cantor subset avoiding $x$. In the product
description it suffices to fix the first free bit opposite to that of
$x$. In particular, any pair of values in $E$ can be prescribed for
the first two entries on such a subset by setting the third to $+\infty$.

\subsection{The law for linear combinations}
Take any finite nonempty family of rational pairs
$(u_\rho,v_\rho)_{\rho\in R}$ with $u_\rho>v_\rho>0$.
We construct an algebraically independent Cantor set $K$ with
coefficients drawn from these pairs and a homeomorphism
$K\to E_R\times\bits$ with first coordinate $F$.
For distinct $x_i\in K$ and $0\ne c\in\Q^r$ write $S=\sum_i c_i$.
When $S=0$ the exponent is infinite. Otherwise we will have
\begin{equation}\label{jointlaw}
 \mu\left(\sum_i c_ix_i\right)
 =\max\big(\{2\}\cup
 \{F(x_i)_\rho:v_\rho S+(u_\rho-v_\rho)c_i=0\}\big).
\end{equation}
Taking the pairs in $R_m$ gives Theorem~\ref{joint}.
Indeed, when $S\ne0$ cancellation requires $c_i$ to have the opposite
sign to $S$. Thus $x$ and $x+y$ have exponent two.
For $ux-vy$ with $(u,v)\in R_m$ we have $S=u-v>0$, so the condition
can hold only at $y$, where it reads
$v_\rho u=u_\rho v$. Reducedness then forces $(u_\rho,v_\rho)=(u,v)$.

\subsection{Encoding the exponents}
Let $C$ be the middle-thirds Cantor set, let $T$ shift the ternary digits
$0,2$ one place to the left, and put
\[
 D=\{t\in C:t\le T^j t\text{ for all }j\ge0\}.
\]
This set is compact by continuity of $T$ on $C$. The map $t\mapsto2/t$,
with $2/0=+\infty$, is a homeomorphism from $D$ to $E$ by
\cite[Theorem~1.3]{F}. Every $t\in D$ other than $1$ has first digit
zero. Indeed, on the upper third $t\le Tt=3t-2$ forces $t=1$.
In particular $1$ is isolated in $D$.

Use the parameter space
\[
 \Omega=\big(D^R\setminus\{(1)_{\rho\in R}\}\big)\times\bits ,
 \qquad \omega=((t_\rho)_\rho,b).
\]
It is compact and homeomorphic to $E_R\times\bits$.
Interleaving the ternary digits of the $t_\rho$ (replacing $2$ by $1$)
with the free bits $b$ gives a continuous injection into $\bits$.
This also identifies $\Omega$ with a Cantor space. To see this, split
each current cell at stage $n$ by code bit $n$ if it varies there,
and otherwise by any varying bit. Such a bit exists because a nonempty
open cell still allows changes to sufficiently late free bits. Both
children are nonempty and clopen. Compactness gives a point on each
infinite branch, and fixing every code bit gives uniqueness. The
continuous address map is therefore a homeomorphism.

List all pairs $(\rho_k,w_k)$ of an index and a nonempty finite binary word
once each, starting at $k=0$. In the block $k^2\le n<(k+1)^2$ put
$\rho=\rho_k$ and write $t_\rho=\sum_{i\ge1}2d_i3^{-i}$.
Use the word
\[
 \underbrace{1\cdots1}_{k+1}\ d_k\cdots d_1 .
\]
Set $a_n(\omega)=v_\rho$ except at a zero of this word for which
$w_k$ is a prefix of the code of $\omega$. In that case use $u_\rho$.
Each coefficient is locally constant, so
$x(\omega)=\sum_{n\ge0}a_n(\omega)/P_{n+1}$ is continuous by uniform
convergence.

\subsection{Independence and the exponent}
Fix distinct parameters $\omega_i$ and coefficients $c_i$ as above.
All sufficiently late words match at most one of their codes, since
$R$ is finite. Conversely, for every $i,\rho$ infinitely many blocks
with index $\rho$ match just $\omega_i$. Use successively longer
prefixes of its code.

Write $b_n=\sum_i c_i a_n(\omega_i)$. If $S\ne0$, each block begins
with $k+1$ copies of $v_\rho S\ne0$. If $S=0$, these positions vanish.
In this case choose $i$ with $c_i\ne0$. The definition of $\Omega$
gives some $\rho$ with $t_\rho(\omega_i)\ne1$. For this $\rho$ the
first digit $d_1$ is zero. Every block with $k\ge1$ and label $\rho$
matching just $\omega_i$ therefore ends with
$b_{(k+1)^2-1}=(u_\rho-v_\rho)c_i\ne0$.

Thus $b_n$ has infinite support in both cases. By \cite[Theorem~1.2]{F}
the family is algebraically independent. In particular $x$ is injective,
hence a homeomorphism onto its image $K$. Set
$F(x(\omega))_\rho=2/t_\rho(\omega)$. This gives the claimed product
decomposition. For $S=0$ the unbounded gaps already give infinite
exponent by \cite[Theorem~1.1]{F}.

Suppose $S\ne0$. If a late block matches $\omega_i$ alone, each zero
of its word produces the coefficient $v_\rho S+(u_\rho-v_\rho)c_i$.
When this coefficient vanishes, put $\theta_k=t_\rho(\omega_i)$.
In all other cases, including a block with no match, put $\theta_k=1$.
Thus the support in this block consists of $k+1$ initial ones followed
by the first $k$ digits of $\theta_k$ in reverse order, with ternary
twos replaced by ones.

Let $t_*$ be the least of $1$ and the $t_\rho(\omega_i)$ for the
cancellations in \eqref{jointlaw}. Since $\theta_k\in D$ we have
$T^j\theta_k\ge\theta_k\ge t_*$ for all $j\ge0$ in every late block.
Infinitely many blocks have $\theta_k=t_*$ by the single matches
above, or simply because $t_*=1$. If $t_*=0$ these blocks end in $k$
zeros, giving infinite exponent.

For $t_*>0$ let $\eta_n=\mathbf1_{\{b_n\ne0\}}$ and set
\[
 s_0=0,\qquad s_{n+1}=(s_n+2\eta_n)/3.
\]
At a surviving position $n$ with a previous surviving term, the
quotient in \cite[Theorem~1.1]{F} is
\[
 \frac{3^{n+1}}{\sum_{j<n}\eta_j3^{j+1}}=\frac{2}{s_n}.
\]
In the initial run
$s_n$ increases weakly and reaches at least $1-3^{-(k+1)}$.
After $i$ further digits, $0\le i\le k$, the first $i$ ternary digits
agree with those of $T^{k-i}\theta_k$. The initial run supplies the next
$k+1$ digits, all equal to two. Consequently
\[
 T^{k-i}\theta_k-3^{-k}\le s_{k^2+k+1+i}\le T^{k-i}\theta_k+3^{-i}.
\]
The lower bound persists into the next initial run with $t_*$
in place of $T^{k-i}\theta_k$. At the end of each block with $\theta_k=t_*$
the bounds agree to within $2\cdot3^{-k}$, and the next position
survives. Thus the lower limit over surviving positions is $t_*$.
The exponent is therefore $2/t_*$, the maximum in \eqref{jointlaw}.
This proves Theorem~\ref{joint}.

\subsection{Why the vector of twos is missing}
\begin{proposition}\label{obstruction}
Let $m\ge2$ be an integer and $A>1$ any rational number, including an integer.
Suppose $x,y$ are algebraically independent over $\A$ and have expansions
with coefficients in $\{1,\ldots,m\}$ on the denominators $P_j$.
For some $(u,v)\in R_m$,
\[
 \max\{\mu(ux-vy),\mu(uy-vx)\}\ge6.
\]
Thus if $\mu(ux-vy)=F(y)_{(u,v)}$ holds for every $(u,v)\in R_m$
and all distinct $x,y$ in such an independent set, at most one point can have all entries of
$F$ equal to two.
\end{proposition}
\begin{proof}
The two sequences differ infinitely often since otherwise $x-y$ is
rational. After interchanging the points if necessary, the ratio of
the coefficient of $y$ to that of $x$ takes some reduced value $u/v>1$
infinitely often. Thus $ux-vy$ has infinitely many zero coefficients
and also infinitely many nonzero coefficients, since it is irrational.
There are arbitrarily late consecutive retained indices $j<j'$ with
$j'\ge j+2$. For such a pair the numerator in \eqref{growthrate}
is at least $9\cdot3^j$ and the denominator is at most
$\tfrac32\,3^j$. The partial-sum lower bound in the proof of
Theorem~\ref{explicit} applies to any bounded integer coefficients
of infinite support. It gives $\mu(ux-vy)\ge6$.
\end{proof}

\section{Integer bases and geometric exponents}\label{integersec}
Let $A\ge2$ be an integer. Each denominator now divides the next.
Keep the signs $\epsilon_j$ from Section~\ref{floorsec}. For any integer $d\ge2$ put
\[
 X_\omega^{(d)}=\sum_{j\ge1}\epsilon_j(\omega)A^{-d^j}.
\]

\begin{theorem}\label{integer}
For every integer $d\ge2$ the entire image is an algebraically
independent Cantor set. Let $\omega_1,\ldots,\omega_r$ be distinct
paths and let $c\in\Q^r\setminus\{0\}$. Put $S=\sum_i c_i$. Then
\[
 \mu\biggl(\sum_i c_i X_{\omega_i}^{(d)}\biggr)
 =\begin{cases}
 +\infty & S=0,\\
 d^2 & S\ne0,\ 2c_i=S\text{ for some }i,\\
 d & \text{otherwise}.
 \end{cases}
\]
In particular the full image for $d=2$ satisfies \eqref{law} with $\tau=4$.
\end{theorem}

For all $d\ge2$, Zhang \cite[Theorem~1, (1.2)]{Z} gives the
exponent on the retained indices $j_\ell$ as
$\limsup_\ell d^{j_{\ell+1}-j_\ell}$. Indeed, $u_\ell=d^{j_\ell}$
satisfies $u_{\ell+1}/u_\ell\ge2$ and the nonzero coefficients
$a(j_\ell)$ have bounded height. The three cases follow from the
support analysis in Proposition~\ref{growth}.

For the formalization we give elementary proofs in the cases needed
here. At $d=2$ we use Hankel matrices. For $d\ge3$ the separation of
distinct rationals suffices, once we control cancellation in the
partial sums.

\begin{lemma}\label{double}
Let $a(j)$ take values in a finite subset of $\Q$, with infinite support
$j_1<j_2<\cdots$. For an integer $A\ge2$ set
$z=\sum_{j\ge1}a(j)A^{-2^j}$. In the following three cases we have
\[
 \mu(z)=\begin{cases}
 2 & \text{if only finitely many coefficients vanish},\\
 4 & \text{if infinitely many vanish but all late zeros are isolated},\\
 +\infty & \text{if }j_{\ell+1}-j_\ell\to\infty.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Clearing the coefficient denominators by a fixed integer preserves
$\mu(z)$, so assume the coefficients are integers. The partial sum
through $j_\ell$ has denominator dividing $A^{2^{j_\ell}}$ and its error
has absolute value $\asymp A^{-2^{j_{\ell+1}}}$, since the next nonzero
term dominates the remaining tail. This gives the lower bound
$\limsup_\ell 2^{j_{\ell+1}-j_\ell}$ and proves irrationality. It also
settles the last case.

Set $v=4$ for isolated zeros and $v=2$ for full support on a tail. Fix a large integer
$M$. For every large $q$ choose $X=A^{2^n}$ and $M\le\ell<2M$ with
$X^\ell\le q<X^{\ell+1}$. This is possible since the next scale is $X^2$.
Write
\[
 Xz=Z+\sum_{t\ge0} f_t X^{-t},\qquad
 f_{2^i-1}=a(n+i)\quad(i\ge0),
\]
where $Z$ is an integer and the remaining $f_t$ are zero.
Put $m=\ell+3$. We seek a nonzero integer polynomial
$P(X)=\sum_{i<D}p_iX^i$ such that the first nonzero row
$h_t=\sum_{i<D}p_i f_{t+i}$ satisfies $t\ge m-1$ and $D+t\le vm$.

If every late coefficient is nonzero, take $D=m$ and annihilate the first $m-1$
rows. The leading $m$ by $m$ Hankel matrix is nonsingular
\cite[Lemma~2.1]{Zbinary}. To see this directly,
let $L$ be the least power of two at least $m$. For $m>1$, each row
$i\ge L/2$ has just one nonzero entry, in column $L-1-i$ (indices
start at zero). The same holds for columns $i\ge L/2$. Expansion along
these rows and columns leaves the leading square of size $L-m<m$.
Induction, starting with the empty square and $f_0\ne0$, proves the claim.

For isolated omissions choose a power $m\le L<4m$ with $f_{L-1}\ne0$.
If $L\le3m$, again annihilate the first $m-1$ rows with $D=m$.
For the least $i$ with $p_i\ne0$, row $L-1-i$ is $p_i f_{L-1}\ne0$,
so $t<L$. If $L>3m$, take $P(X)=X^{L-m}$. Its first nonzero row
is $m-1$, since the preceding powers lie at or below $L/2$.

For fixed $M$ a finite list of polynomials suffices, by the finite
alphabet and the bounds on the rows used. Hence $XP(X)z$ differs from
an integer by a quantity of absolute value $\asymp_M X^{-t}$.
This is less than $1/(2q)$ for large $q$, since $t\ge\ell+2$.
As $XP(X)p/q$ lies in $q^{-1}\Z$, it follows that
\[
 |z-p/q|\gg_M X^{-D-t}\ge q^{-v(1+3/M)}.
\]
Letting $M$ grow proves both upper bounds.
\end{proof}

\begin{lemma}\label{higher}
Let $A\ge2$ and $d\ge3$ be integers. Suppose $a(j)$ takes values
in a finite subset of $\Q$ and has infinite support
$j_1<j_2<\cdots$. Then
\[
 \mu\biggl(\sum_{j\ge1}a(j)A^{-d^j}\biggr)
 =\limsup_{\ell\to\infty}d^{j_{\ell+1}-j_\ell}.
\]
\end{lemma}
\begin{proof}
We extend the cubic calculation in \cite[\S1]{F}. Clear the
coefficient denominators and write $Q_n=A^{d^n}$. Denote the sum
by $x$ and its truncation through $n$ by $s_n$. If $k$ is the next
retained index after $n$, then for all large $n$
\[
  (2Q_k)^{-1}\le |x-s_n|\le C/Q_k .
\]
Indeed, the first omitted term has size at least $1/Q_k$ and the
remaining terms contribute $O(1/Q_k^d)$. Take $C\ge1$ also bounding
the absolute values of the coefficients. Since $Q_n s_n$ is integral,
taking $n=j_\ell$ gives the lower bound as in Lemma~\ref{double}.

Let $v$ denote the upper limit. We may suppose $v<\infty$.
Fix $r>v\ge d$. For a large denominator $q$ take the least $n$
with $Q_n^{d-1}\ge2Cq$. Then
$Q_n<(2Cq)^{d/(d-1)}\le(2Cq)^2$. If $p/q\ne s_n$, then
\[
 |x-p/q|\ge (qQ_n)^{-1}-C/Q_n^d
          \ge (2qQ_n)^{-1}\gg q^{-3}.
\]
If $p/q=s_n$, let $j\le n$ be the last retained index and put
$R=Q_{j-1}$. With $z=a(j)\ne0$ we have
$pR^d=q(uR^{d-1}+z)$ for some integer $u$.
Multiplication by $z-uR^{d-1}$ gives $R^d\mid qz^2$ since
$2(d-1)\ge d$. Hence $Q_j\le C^2q$. As $q\to\infty$ also $j\to\infty$. The next retained
index $k$ therefore satisfies $Q_k\le Q_j^r$ eventually. It follows
that $|x-p/q|\ge (2Q_k)^{-1}\gg_r q^{-r}$. This proves the upper
bound by letting $r$ decrease to $v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{integer}]
By Proposition~\ref{growth} and its proof, $a(j)=\sum_i c_i\epsilon_j(\omega_i)$
has infinite support. Its consecutive gaps tend to infinity when $S=0$.
For $S\ne0$ there are infinitely many zeros, eventually isolated, if
some $2c_i=S$, and only finitely many zeros otherwise. Since $a(j)$
takes only finitely many rational values, Lemma~\ref{double} gives
the formula for $d=2$. For $d\ge3$ Lemma~\ref{higher} gives the
same trichotomy, since the upper limit of the gaps is respectively
$+\infty$, two or one.

For every $d\ge2$ the same infinite-support argument shows that
no nonzero rational linear form annihilates all sufficiently late
sign vectors. Theorem~1.2 of \cite{F} therefore gives algebraic
independence on each tuple of distinct paths. In particular the map
is injective. Each sign is locally constant, and the summands are
bounded in absolute value by $2^{-2^j}$ uniformly in $\omega$. The
series therefore defines a continuous map. Compactness of the path
space makes it a homeomorphism onto the full image.
\end{proof}

\section{Scope of the formal verification}\label{formal}
The declarations in the table belong to \code{CantorSpectrum}. Its predicate
\code{Spectrum} combines the Cantor property, algebraic independence
over $\A$ and \eqref{law}. The lemma \code{exponent\_eq} identifies
the reduced-fraction exponent with the supremum defined using
mathlib's \code{LiouvilleWith}. The files
\code{SpectrumReview/Challenge.lean} and \code{adelic/SixReview/Challenge.lean}
state results with only mathlib definitions. The first includes
Theorems~\ref{main} and~\ref{integer} and the second gives
Theorems~\ref{six} and~\ref{joint}, including \eqref{jointlaw} for $R_m$.
The corresponding \code{Solution.lean} files
derive the statements from the library.

Proposition~\ref{zero} corresponds to \code{dimension\_zero\_of\_differences}.
For Theorem~\ref{universal}, \code{Random.ae\_universal} quantifies
over $\tau$, $n_1$ and the listing inside the almost-sure conclusion.

\paragraph{The numbering in Section~\ref{algorithm}.}
The enumeration \code{Random.Greedy.tests} uses mathlib's
\code{Encodable.decode} on the type
\[
 \operatorname{Fin}(4)\times
 \operatorname{Option}\big((\N\times\N\times\Z)
 \oplus (\mathcal P\times\N\times\N\times\N\times\N)\big),
 \qquad \mathcal P=\operatorname{List}(\Q\times\operatorname{List}(\N)).
\]
Products associate to the right. The first component is the residue.
An absent optional entry selects the interval of zeros for this residue.
Failure to decode the whole pair selects the same test at residue zero.
The two summands encode $(C,R,S)$ and $(P,r,D,M,l)$, respectively.
A polynomial code lists terms, each given by a rational coefficient
and a list of variable indices whose entries specify the factors.
Indices start at zero and an index at least $r$ gives a zero factor.

\paragraph{The executable rule.}
Lean proves that the finite recursion produces the unique sequence
specified by Theorem~\ref{effective} and that its output is universal.
The implementation constructs each prefix by finite rational operations.
In \code{Random.FiniteBits}, \code{word} constructs a word of length
$n$ and \code{compatible} identifies its shorter prefixes.
The theorem \code{output\_eq} identifies $b_{n+1}$ with
\code{Random.universalBits} applied to $n$, since Lean indexes bits
from zero.
The first two bits are evaluated in \code{checks/UniversalBits.lean}.

\paragraph{Reciprocal series.}
The proofs of Theorems~\ref{six}, \ref{orbit} and~\ref{joint} use the floor
estimates of \cite{F}. In Theorem~\ref{integer} we use its
independence criterion for all $d\ge2$ and prove the exponent
formulas directly.

\paragraph{Versions.}
The \href{https://github.com/ixixi/cantor-irrationality-spectrum/tree/paper-20261224}{accompanying Lean sources} have two builds. The root uses Lean 4.35.0, mathlib \code{56a0058} and
the \href{https://github.com/ixixi/reciprocal-floor-series/tree/d343f2dcde67bc1084c93f54c8e1b5e83f99f6e5}{reciprocal floor series library at \code{d343f2d}}.
For Theorems~\ref{six}, \ref{orbit} and~\ref{joint} the \code{adelic} build uses Lean 4.35.0-rc3,
mathlib \code{5e0c4e5} and
\href{https://github.com/ixixi/reciprocal-floor-series/tree/d343f2dcde67bc1084c93f54c8e1b5e83f99f6e5/adelic}{the library's \code{adelic} package at \code{d343f2d}}.
In \code{ExplicitSix.lean} the proof applies
\code{explicit\_of\_finite\_estimates} to the two estimates
\code{separation\_rat} and \code{prefix\_estimate\_rat} from
\code{FloorAdelic}. The proof in \code{OrbitSpectrum.lean} uses
\code{Follows.growth\_eq} from the same library.

\begin{center}
\small
\begin{tabular}{@{}p{.40\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\hline
Mathematical step & Lean declarations\\ \hline
Lemma~\ref{prefix} and zero blocks &
\code{prefixSeparation}, \code{single\_hits}, \code{zero\_blocks\_iff}\\
Fair bits and eventual positivity of $V_t$ &
\code{Random.fairBits\_on}, \code{Random.ae\_increment\_pos}\\
Lemma~\ref{det} & \code{determinant\_count}\\
Continuity and the lower bounds for \eqref{random} &
\code{Random.continuous\_point}, \code{Random.lower}\\
Proposition~\ref{ai} &
\code{Random.corr\_independent\_all}, \code{Random.ae\_independent\_upto}\\
Section~\ref{approx}, upper bounds &
\code{Random.prefix\_estimate}, \code{Random.fair\_summable}\\
Theorems~\ref{main} and~\ref{universal} &
\code{spectrum\_exists}, \code{Random.ae\_universal}\\
Section~\ref{algorithm}, rational scores &
\code{Random.Greedy.tests}, \code{Random.FiniteBits.score}\\
Theorem~\ref{effective}, recursion and universality &
\code{Random.FiniteBits.rule\_iff},
\code{Random.FiniteBits.unique\_universal}\\
Proposition~\ref{growth} &
\code{growth\_eq\_subsequence}, \code{subsequence\_trichotomy}\\
Theorem~\ref{explicit} &
\code{floor\_series\_lower}, \code{floor\_cantor\_lower}\\
Theorem~\ref{differences} &
\code{floor\_differences\_independent}\\
Theorem~\ref{six} & \code{explicit\_six}, \code{spectrum\_six}\\
Theorem~\ref{orbit} & \code{Orbit.explicit}, \code{Orbit.attainable},
\code{Orbit.eight}, \code{Orbit.powers}\\
Theorem~\ref{joint} and the triple &
\code{Joint.joint\_spectrum}, \code{Joint.three\_letters}\\
General pairs in \eqref{jointlaw} &
\code{Joint.family\_exists}, \code{Joint.growth\_law}\\
Proposition~\ref{obstruction} &
\code{Joint.ratio\_obstruction}, \code{Joint.all\_two\_fiber\_subsingleton}\\
Lemma~\ref{double} &
\code{DoublePower.full}, \code{DoublePower.isolated}, \code{DoublePower.sparse}\\
Lemma~\ref{higher} & \code{PowerGap.exact\_formula}\\
Theorem~\ref{integer} &
\code{integer\_path\_gap}, \code{integer\_spectrum}, \code{DoublePower.spectrum}\\ \hline
\end{tabular}
\end{center}

\paragraph{Use of AI.}
OpenAI Codex drafted the English manuscript, developed the Lean proofs,
proved Theorem~\ref{differences}, and developed the proofs in
Sections~\ref{indsec} and~\ref{approx} using sparse corrections and finite prefix counts. Gemini Carbon and GPT~6.3 Astra suggested extending the deterministic
construction beyond six. GPT~6.3 Astra also suggested computing a universal sequence and the integer-base
independence criterion used in Theorem~\ref{integer}. Codex developed
the proofs of Theorems~\ref{orbit} and~\ref{integer}.
Astra suggested realizing the full spectrum of $\mu(2x-y)$ on one set.
Codex extended this construction to simultaneous ratios and proved
the restriction on the vector of twos.

\end{document}